\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=28.5mm,top=29mm,bottom=30mm]{geometry}
\usepackage{amsmath,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Dunford--Pettis property for Lipschitz-free spaces over Banach spaces}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\operatorname{Id}}
\newcommand{\Prob}{\mathcal P_f}
\newcommand{\dd}{\,d}
\DeclareMathOperator{\spanop}{span}
\allowdisplaybreaks[2]
\title[The Dunford--Pettis property for Lipschitz-free spaces]
{The Dunford--Pettis property for Lipschitz-free spaces over Banach spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 21, 2026}

\begin{document}
\begin{abstract}
We characterize the Banach spaces $X$ for which $\F(X)$ has the Dunford--Pettis
property by a condition on transportation costs on $X$. We prove that
$\F(X)$ has this property whenever $X$ embeds isomorphically into an
$\ell_1$-sum of finite-dimensional spaces. In particular, $\F(\ell_1)$
has the Dunford--Pettis property. We give a Schur space for which the
conclusion fails. Finally, we construct a compact set $K\subset L_1[0,1]$
such that $\F(X)$ contains a complemented copy of $\ell_2$ whenever
$K$ embeds bi-Lipschitzly into $X$. This applies to $L_1[0,1]$ and $c_0$.
\end{abstract}
\maketitle

\section{Introduction}

All Banach spaces are real. For a pointed metric space $(M,0)$ let
$\Lip_0(M)$ denote the Banach space of Lipschitz functions $f\colon M\to\R$
vanishing at $0$, with the Lipschitz constant as norm. We write
$\delta_x(f)=f(x)$ and
\[
  \F(M)=\overline{\spanop}\{\delta_x:x\in M\}\subset\Lip_0(M)^* .
\]
Thus $\|\delta_x-\delta_y\|=d(x,y)$ and $\F(M)^*=\Lip_0(M)$.
The scalar Lipschitz extension theorem identifies $\F(K)$ isometrically
with a subspace of $\F(M)$ whenever $0\in K\subset M$.
Every Lipschitz map $f\colon M\to E$ into a Banach space with $f(0)=0$
induces a bounded linear operator $\widehat f\colon\F(M)\to E$ given by
$\widehat f\delta_x=f(x)$, with $\|\widehat f\|=\Lip(f)$.

We use the sequential characterization of the Dunford--Pettis property
(DPP). A Banach space $E$ has the DPP if
\[
 u_n\longrightarrow 0\ \text{weakly in }E,\qquad
 f_n\longrightarrow 0\ \text{weakly in } E^*
 \quad\Longrightarrow\quad f_n(u_n)\longrightarrow 0 .
\]
The DPP passes to complemented subspaces. To see this, apply the
adjoint of a projection to the sequence of functionals.

Mason \cite{M} proved that $\F(\R^d)$ has the DPP for every $d\in\N$
and asked about $\F(\ell_1)$ in Problem~4. The distinction between
finite and infinite dimension already appears for the functions
$f_n(x)=x_n$ on $\ell_1$. They are weakly null in $\Lip_0(\ell_1)$,
since they are the images of the unit vectors under the natural
map from $c_0$. Nevertheless $\|Df_n(x)\|=1$ at every point.

\begin{theorem}\label{positive}
Suppose that $X$ embeds isomorphically into
$\big(\bigoplus_{\gamma\in\Gamma} E_\gamma\big)_{\ell_1}$, where each
$E_\gamma$ is finite dimensional. Then $\F(X)$ has the DPP.
In particular $\F(\ell_1(\Gamma))$ has the DPP for every set $\Gamma$.
\end{theorem}

We give a criterion involving only distances in $X$, finite
transport plans and families of finite subsets of $\N$ (Theorem~\ref{criterion}).
The proof of Theorem~\ref{positive} uses this criterion and a modification of
the product construction of Bourgain \cite{B}. We keep track of the
coordinates already used, as in Silber \cite[Lemmas 2.11 and 2.12]{S}.
The main point for subspaces is to replace the part of a distance outside
these coordinates by a distance on a new finite set of coordinates.
We do this by taking a minimum over a compact convex set. No projection
onto $X$ is needed.

There is a simple necessary condition. If $\F(X)$ has the DPP, then $X$
has the DPP. Indeed, given weakly null sequences $(x_n)$ in $X$ and
$(x_n^*)$ in $X^*$, put $Y=\overline{\spanop}\{x_n:n\in\N\}$.
The lifting theorem of Godefroy and Kalton \cite{GK} gives a bounded
linear map $J\colon Y\to\F(Y)\subset\F(X)$ such that $\beta_XJ y=y$,
where $\beta_X\delta_x=x$. Apply the DPP to $Jx_n$ and $\beta_X^*x_n^*$.
This argument includes nonseparable $X$. The next two results show
limitations of the converse.

\begin{theorem}\label{schur}
There is a separable Banach space $X$ with the Schur property such that
$\F(X)$ fails the DPP.
\end{theorem}

\begin{theorem}\label{diffuse}
There is a compact set $K\subset L_1[0,1]$ such that if $K$ embeds
bi-Lipschitzly into a Banach space $X$, then $\F(X)$ contains a
complemented copy of $\ell_2$. In particular $\F(L_1[0,1])$ and
$\F(c_0)$ fail the DPP.
\end{theorem}

In Theorem~\ref{schur} we use the tree norm of Talagrand \cite{T} and
the random choice of nodes in \cite[Section 3]{S}. In Theorem~\ref{diffuse}
we adapt the averaging construction of Hamad \cite{H}. The new feature
there is a choice of functionals with a pointwise square sum bound along
each branch. This permits an extension into $\ell_2$ after a change of
the ambient space. Corollary~\ref{Lone} gives the classification for $L_1(\mu)$.

\section{A criterion in terms of transportation costs}

For a normed space $V$, a $V$-valued charge on $X$ is a finitely supported
function $m\colon X\to V$ with $\sum_x m(x)=0$. Write $[x]$ for the unit
mass at $x$. Put
\begin{equation}\label{cost}
 \T_V(m)=\inf\left\{\sum_{j=1}^r\|x_j-y_j\|\,\|v_j\|_V:
 m=\sum_{j=1}^r v_j([x_j]-[y_j])\right\}.
\end{equation}
The points $x_j,y_j$ range over $X$, including points outside the support of
$m$. This is a norm. For definiteness one can test $m$ against a scalar
Lipschitz function isolating one point of its support and a functional
on $V$. We write $\T=\T_{\R}$. For a scalar charge we have
\begin{equation}\label{scalar}
 \T(m)=\Big\|\sum_x m(x)\delta_x\Big\|_{\F(X)}.
\end{equation}
Indeed, on a finite set containing the support and $0$, the polar of the
convex hull of the normalized differences of evaluations is the unit ball
of the Lipschitz functions vanishing at $0$. Scalar extension gives
\eqref{scalar} and shows that a minimizing plan exists on this finite set.
We identify a scalar charge with the element in \eqref{scalar}.

Let $\A$ be a hereditary family of finite subsets of $\N$ containing
the singletons and compact in $\{0,1\}^{\N}$ under the identification
with characteristic functions. For hereditary families compactness means that no infinite subset of
$\N$ has all its finite subsets in $\A$. Define
\[
  p_\A(a)=\max_{F\in\A}\sum_{i\in F}|a_i|\qquad(a\in c_{00}),
  \qquad \T_\A=\T_{(c_{00},p_\A)}.
\]
Let $\Prob(J)$ be the set of finitely supported probability vectors
on $J\subset\N$. We denote the unit vectors of $c_{00}$ by $e_n$.

\begin{theorem}\label{criterion}
For a Banach space $X$ the following assertions are equivalent.
\begin{enumerate}
\item $\F(X)$ has the DPP.
\item For every compact convex $K\subset X$ with $0\in K$ and every
sequence of scalar charges $m_n$ supported on $K$ with $\T(m_n)\le1$ and
\begin{equation}\label{cancel}
 \inf_{\lambda\in\Prob(J)}\T\Big(\sum_n\lambda_n m_n\Big)=0
 \qquad\text{for every infinite }J\subset\N ,
\end{equation}
one has, for every family $\A$ as above,
\begin{equation}\label{vector}
 \inf_{\lambda\in\Prob(\N)}
    \T_\A\Big(\sum_n\lambda_n e_n m_n\Big)=0 .
\end{equation}
\end{enumerate}
\end{theorem}

In \eqref{vector} the mass from $m_n$ travels in coordinate $n$.
On each edge the cost per unit length is the largest total absolute
mass carried by a set of coordinates in $\A$. Both tests involve
only finite sums of distances. The number of points and the number
of coordinates are unrestricted.

\begin{lemma}\label{domination}
The sequence $(e_n)$ is weakly null in $(c_{00},p_\A)$. Conversely,
for every weakly null sequence $(f_n)$ in the unit ball of a Banach
space $E$ there is such a family $\A$ with
\begin{equation}\label{dom}
 \Big\|\sum_n a_n f_n\Big\|\le 2p_\A(a)\qquad(a\in c_{00}).
\end{equation}
\end{lemma}
\begin{proof}
On the compact space $\A\times\{-1,1\}^{\N}$ the functions
$(F,\sigma)\mapsto \sigma_n\one_F(n)$ are bounded and pointwise null.
They realize the norm $p_\A$, so the first assertion follows from the
representation of functionals on spaces of continuous functions by
measures and dominated convergence.

For the converse take the empty set, the singletons and all nonempty
finite $F$ for which some $z\in B_{E^*}$ satisfies
\[
 |z(f_i)|\ge 2^{-\min F}\qquad(i\in F).
\]
The family is hereditary. If all initial segments of an infinite set
belonged to it, weak-star compactness would give one $z$ satisfying the
same positive lower bound on that set. Thus the family is compact.
For $z\in B_{E^*}$ and $m\ge1$ the set
$\{i\ge m:|z(f_i)|\ge2^{-m}\}$ belongs to $\A$. Since
$t\le\sum_{m\ge1}2^{-m}\one_{\{t\ge2^{-m}\}}$ for $0\le t\le1$, we obtain
\[
 \sum_i |a_i|\,|z(f_i)|
 \le\sum_{m\ge1}2^{-m}\sum_{\{i:\,|z(f_i)|\ge2^{-m}\}}|a_i|
 \le \sum_{m\ge1}m2^{-m}p_\A(a)=2p_\A(a).
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}]
By \eqref{scalar} and separation, \eqref{cancel} is equivalent to weak
nullity of $(m_n)$ in $\F(X)$. Indeed, if a functional does not tend
to zero on the sequence, it is bounded below by a positive constant
on a subsequence after a possible change of sign. The converse follows
by separating zero from a closed convex hull.

Suppose that \eqref{vector} fails. Separation in the norm \eqref{cost}
gives a norm-one functional $L$ on the space of vector charges and
$\delta>0$ with $L(e_n m_n)\ge\delta$ for every $n$. Define
\[
 f_n(x)=L\big(e_n([x]-[0])\big).
\]
Testing on a single edge gives
\begin{equation}\label{witness}
 \Big\|\sum_n a_n f_n\Big\|_{\Lip}\le p_\A(a),\qquad
 \pair{m_n}{f_n}\ge\delta .
\end{equation}
By Lemma~\ref{domination}, $(f_n)$ is weakly null in $\Lip_0(X)$.
This proves that (1) implies (2).

Conversely, if the DPP fails, take weakly null sequences
$(u_n)\subset B_{\F(X)}$ and $(f_n)\subset B_{\Lip_0(X)}$ such that
$\pair{u_n}{f_n}\ge 4\delta>0$ for every $n$, passing to a subsequence
and changing signs if necessary. By the compact reduction theorem
\cite[Theorem 2.3]{ANPP} there are a compact set $K$ containing $0$ and
a weakly null sequence $v_n\in\F(K)$ with $\|v_n-u_n\|\le\delta$.
Indeed, the map in that theorem is a uniform limit on $\{u_n:n\in\N\}$
of bounded linear operators, which gives the asserted weak nullity.
Replace $K$ by its closed convex hull, still compact by the finite
net criterion. Approximate $v_n$ by scalar charges on $K$ within
$\delta/n$ and divide those charges by $2$. The resulting $m_n$ satisfy
$\T(m_n)\le1$, \eqref{cancel} and $\pair{m_n}{f_n}\ge\delta$.

Choose $\A$ from Lemma~\ref{domination} for $(f_n)$. On vector charges
the functional $m\mapsto\sum_{x,i}m(x)_i f_i(x)$ has norm at most $2$
by \eqref{dom} applied on each edge. Its value on every charge in
\eqref{vector} is at least $\delta$. This contradicts (2).
\end{proof}

\section{Subspaces of sums of finite-dimensional spaces}

Write $Z=(\bigoplus_{\gamma\in\Gamma}E_\gamma)_{\ell_1}$. Let $P_A$
be the coordinate projection in $Z$ associated with $A\subset\Gamma$,
and let $Q_A=I-P_A$. We assume $X\subset Z$ is a closed subspace.
The images of $P_A|_X$ and $Q_A|_X$ are considered in $Z$.

\begin{lemma}\label{block}
Let $0\in K\subset X$ be compact and convex, $A\subset\Gamma$ finite
and $0<\eps<1$. There are finitely many $v_1,\ldots,v_r\in B_X$ with
the following property. Let $u\colon X\to\R$ be $1$-Lipschitz,
$u(0)=0$, with Lipschitz directional derivatives $D_{v_i}u$ on $X$.
Set $\alpha(x)=\max_i|D_{v_i}u(x)|$.
For every $\eta>0$ there are a finite $B\supseteq A$ and
$g\in\Lip_0(K)$ with $\|g-u\|_{\infty,K}<\eta$ such that on every
segment $z(t)=x+tw$, $0\le t\le1$, in $K$,
\begin{equation}\label{bound}
 |(g\circ z)'(t)|\le
  \big(\alpha(z(t))+4\eps\big)\|w\|+2\|P_{B\setminus A}w\|
 \quad\text{for almost every }t.
\end{equation}
\end{lemma}

\begin{proof}
Since $P_A$ has finite rank, we may take $v_i\in B_X$ such that
the $P_Av_i$ form an $\eps$-net of $P_A(B_X)$.
For a unit vector $v\in X$ choose $i$ with $\|P_A(v-v_i)\|\le\eps$.
Additivity of the norm on disjoint coordinates yields
\[
 \|Q_Av_i\|\le 1-\|P_Av_i\|\le\|Q_Av\|+\eps,\qquad
 \|v-v_i\|\le 2\eps+2\|Q_Av\|.
\]
Take $L\ge1$ bounding the Lipschitz constants of the derivatives and
hence of $\alpha$. For $s=\|x-y\|>0$ apply the preceding estimate
to $v=(x-y)/s$ and integrate along $y+[0,s]v_i$. We get
\begin{equation}\label{before}
 |u(x)-u(y)|\le (\alpha(y)+2\eps)s+2\|Q_A(x-y)\|+Ls^2.
\end{equation}

For finite $B\supseteq A$ put $\Delta_B=\sup_{z\in K}\|Q_Bz\|$.
By compactness $\Delta_B$ can be made arbitrarily small. For $x\in K$ let
\[
 h(x)=\min_{y\in K}\left\{u(y)+(\alpha(y)+3\eps)\|x-y\|
            +2\|P_{B\setminus A}(x-y)\|+L\|x-y\|^2\right\}.
\]
The functions in the minimum are uniformly Lipschitz on $K$.
Taking $y=x$ gives $h(x)\le u(x)$. By \eqref{before} each expression
in braces is at least $u(x)+\eps\|x-y\|-4\Delta_B$. In particular
\[
 0\le u(x)-h(x)\le4\Delta_B,\qquad
 \|x-y\|\le4\Delta_B/\eps\quad\text{for every minimizer }y.
\]
Choose $B$ with $8\Delta_B<\eta$ and $12L\Delta_B\le\eps^2$.
Put $g=h-h(0)$. At a point $t\in(0,1)$ of differentiability of
$h\circ z$, fix a minimizer $y$ for $z(t)$. Use the same $y$ as a
competitor at $z(t+\tau)$ and $z(t-\tau)$. Letting $\tau\downarrow0$
bounds the absolute derivative by
\[
  \big(\alpha(y)+3\eps+2L\|z(t)-y\|\big)\|w\|
       +2\|P_{B\setminus A}w\|.
\]
Since $\alpha(y)\le\alpha(z(t))+L\|z(t)-y\|$, the choice of $B$
gives \eqref{bound}. Also $\|g-u\|_{\infty,K}\le8\Delta_B<\eta$.
\end{proof}

\begin{remark}
For $X=\ell_1$ there is a shorter proof of Lemma~\ref{block}. Take the
coordinate vectors $e_i$, $i\in A$, as the directions, adding $0$ if
$A$ is empty. Choose $B\supseteq A$ finite so large that $g=u\circ P_B$
approximates $u$ within $\eta$ on $K$ and
$\alpha(P_Bx)\le\alpha(x)+\eps$ there. Along a segment first vary
the coordinates of $A$ and then those of $B\setminus A$. Continuity
of the partial derivatives on the first group and the Lipschitz bound
on the second give, almost everywhere,
\[
 |(g\circ z)'(t)|\le
 \big(\alpha(z(t))+\eps\big)\|P_A w\|_1+\|P_{B\setminus A}w\|_1 .
\]
This is the only place where the argument for $\ell_1$ needs to be
modified for arbitrary subspaces.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{positive}]
A linear isomorphism induces an isomorphism of free spaces, so we may
assume that $X$ is a closed subspace of $Z$. Suppose condition (2)
of Theorem~\ref{criterion} fails. Use its proof to obtain $K,m_n,\A$
and $f_n$ satisfying \eqref{cancel} and \eqref{witness}.
In particular $\|f_n\|_{\Lip}\le1$ and $f_n\to0$ uniformly on $K$,
by pointwise convergence and compactness.

\smallskip
\noindent\textit{The measures on the segments.}
Write $m_n=\sum_j c_{nj}([x_{nj}]-[y_{nj}])$ using a minimizing
plan on $K$, with $c_{nj}\ge0$. Define positive measures $\nu_n$ on
$K$ by
\[
 \int_K b\dd\nu_n
 =\sum_j c_{nj}\|x_{nj}-y_{nj}\|\int_0^1
 b\big(y_{nj}+t(x_{nj}-y_{nj})\big)\dd t .
\]
They have mass at most one. There is an infinite set $I\subset\N$
along which $\nu_n$ converges weak-star to a measure $\nu$ on $K$,
since $K$ is compact metrizable.
For $h\in\Lip_0(K)$ and continuous $b\ge0$, suppose that on each segment
$z(t)=x+tw$ we have $|(h\circ z)'(t)|\le b(z(t))\|w\|$ almost everywhere.
Integration on the segments of the plan gives
\begin{equation}\label{measure}
  |\pair{m_n}{h}|\le\int_K b\dd\nu_n .
\end{equation}

\smallskip
\noindent\textit{Selection of the functions.}
Fix $\eps_k>0$ with $\sum_k\eps_k<\delta/100$, where $\delta$ is as
in \eqref{witness}. Start with $A_0=\varnothing$ and $p_0=1$.
We choose increasing $n_k\in I$, increasing finite sets $A_k\subset\Gamma$,
Lipschitz functions $\alpha_k\colon K\to[0,1]$ and $g_k\in\Lip_0(K)$.
Write $p_k=p_{k-1}(1-\alpha_k)$. We require
\begin{align}
 \int_K\alpha_k\dd\nu&\le\eps_k,&
 \int_K(1-p_{k-1})\dd\nu_{n_k}&\le \sum_{i\le k}\eps_i,
                                                        \label{requirements1}\\
 \pair{m_{n_k}}{g_k}&\ge 3\delta/4,&
 \|g_k\|_{\infty,K}\Lip(p_{k-1})&\le\eps_k,              \label{requirements2}
\end{align}
and \eqref{bound} for $g_k,\alpha_k$ with $A=A_{k-1}$, $B=A_k$
and $\eps=\eps_k$.

Suppose that the choices through $k-1$ have been made. Take the
directions $v_1,\ldots,v_r$ of Lemma~\ref{block} for $A_{k-1}$ and
$\eps_k$. Set $b_k=\eps_k/(1+\Lip(p_{k-1}))$. Since
$1-p_{k-1}\le\sum_{i<k}\alpha_i$, on an infinite tail $J$ of $I$
the second inequality of \eqref{requirements1} holds with $n$ in
place of $n_k$, and $\|f_n\|_{\infty,K}<b_k/3$. Take the tail after
all previously chosen indices. By Lemma~\ref{domination} and Mazur's
theorem there is $\lambda\in\Prob(J)$ with $r p_\A(\lambda)<\eps_k$.

Smooth the finitely many $f_n$ for $n\in\supp\lambda$ by convolution
with the same smooth probability kernel $\rho$ of small support on
$H=\spanop\{v_1,\ldots,v_r\}$. More explicitly, set
\[
 u_n(x)=\int_H(f_n(x-y)-f_n(-y))\rho(y)\dd y .
\]
For $H=\{0\}$ take $u_n=f_n$. This operation is linear and contractive
in Lipschitz norm. The derivatives along $H$ are Lipschitz on $X$, as
is seen by differentiating the kernel. By shrinking the support we get
$\|u_n-f_n\|_{\infty,K}<b_k/3$ and
$\pair{m_n}{u_n}>7\delta/8$ simultaneously, since the charges under
consideration are finitely many and finitely supported. For $x\in K$
and $1\le i\le r$, choosing signs in \eqref{witness} gives
\[
 \sum_n\lambda_n|D_{v_i}u_n(x)|
 =\max_{\sigma_n=\pm1}\Big|D_{v_i}\Big(\sum_n\sigma_n\lambda_n u_n\Big)(x)\Big|
 \le p_\A(\lambda).
\]
Consequently $\sum_n\lambda_n\int_K\max_i|D_{v_i}u_n|\dd\nu
\le r p_\A(\lambda)<\eps_k$. Choose $n_k\in\supp\lambda$ for which
the integral is at most $\eps_k$ and put
$\alpha_k=\max_i|D_{v_i}u_{n_k}|$ on $K$.
Lemma~\ref{block} applied to $u_{n_k}$ with sufficiently small
$\eta<b_k/3$ gives $g_k$ and $A_k$ satisfying \eqref{requirements2}.
This completes the induction.

\smallskip
\noindent\textit{The contradiction.}
Set $h_k=p_{k-1}g_k$. On any segment $z(t)=x+tw$ in $K$ all the
scalar functions in the construction are differentiable almost
everywhere in $t$, simultaneously. The product rule and \eqref{bound}
give, at such points,
\[
 |(h_k\circ z)'|
 \le \big(p_{k-1}\alpha_k+5\eps_k\big)\|w\|
      +2\|P_{A_k\setminus A_{k-1}}w\|,
\]
where the functions on the right are evaluated at $z(t)$.
Now $p_{k-1}\alpha_k=p_{k-1}-p_k$, and the sets
$A_k\setminus A_{k-1}$ are disjoint. Summing and integrating gives
\[
 \sum_k|h_k(x)-h_k(y)|\le \big(3+5\sum_k\eps_k\big)\|x-y\|
 \qquad(x,y\in K).
\]
Hence $x\mapsto(h_k(x))_k$ is a Lipschitz map from $K$ into $\ell_1$
vanishing at $0$. By \eqref{cancel} the $m_{n_k}$ are weakly null in
$\F(K)$, since the scalar cost is unchanged on $K$. Their images under
the linearization are norm null by the Schur property of $\ell_1$.

On the other hand, \eqref{bound} yields $\Lip(g_k)\le4$.
Using \eqref{measure} for $(1-p_{k-1})g_k$ with
$b=4(1-p_{k-1})+\eps_k$ we obtain
\[
 \pair{m_{n_k}}{h_k}
 \ge 3\delta/4-4\sum_{i\le k}\eps_i-\eps_k>\delta/2.
\]
This contradicts norm convergence of the images and proves the theorem.
\end{proof}

\section{A Schur space}

\begin{proof}[Proof of Theorem~\ref{schur}]
Let $T=\bigcup_{d\ge1}\{0,1\}^d$, ordered by extension. For a finite
array $z$ on $T$ put
\[
 b_s(z)=\sup_{t\succeq s}|z_t|,\qquad
 N(z)=\sup_{d\ge1}\left(\sum_{|s|=d} b_s(z)^2\right)^{1/2}.
\]
This is the norm used in \cite{T,S}. Let $Y$ be the completion of
$c_{00}(T)$ under the norm
\[
 \|y\|_Y=\sup\left\{\left|\sum_t y_tz_t\right|:
                       z\in c_{00}(T),\ N(z)\le1\right\},
\]
and let $v_t$ denote its coordinate vectors. The coordinate projections
are contractive. Since $N(z)\le\|z\|_2$, we have
$\|y\|_2\le\|y\|_Y$. Moreover, if $t_1,\ldots,t_m$ have distinct
prefixes of a common length $d$, then
\begin{equation}\label{orthogonal}
 \Big\|\sum_i a_i v_{t_i}\Big\|_Y=\Big(\sum_i|a_i|^2\Big)^{1/2}.
\end{equation}
The upper bound follows from the term at depth $d$ in $N$.

\smallskip
\noindent\textit{The Schur property.}
We include the argument. If $Y$ fails the Schur property, there is a
normalized weakly null sequence. Projections onto finitely many levels
tend to zero in norm on this sequence. Passing to a subsequence and
perturbing by errors tending to zero, we get normalized weakly null
vectors $y_j$ supported on successive finite intervals of levels.
Choose $z_j$ on the same intervals with $N(z_j)\le1$ and
$\pair{y_j}{z_j}>1/2$. By a diagonal selection assume that
$b_s(z_j)\to b_s$ for all $s$. At each depth the vector $(b_s)_{|s|=d}$
has Euclidean norm at most one. Pass to a further subsequence so that
for $j\ge2$,
\[
 \left(\sum_{|s|=d}|b_s(z_j)-b_s|^2\right)^{1/2}\le 2^{-j}
\]
whenever $d$ is at most the last level of the preceding selected interval.

Every finite initial sum of the $z_j$ has $N$-norm at most $3$.
Indeed, at depth $d$ take the first interval whose last level is at
least $d$, if one exists in the sum. Earlier intervals contribute
nothing. This interval contributes at most one in Euclidean norm,
and the coordinatewise supremum for all later intervals is bounded by
$(b_s)_{|s|=d}$ plus the sum of the absolute errors. The coordinatewise
sum of all the $z_j$ therefore defines a functional on $Y$ taking
values greater than $1/2$ on the $y_j$, a contradiction.

\smallskip
\noindent\textit{Random directions.}
Put $X=\R\oplus_1 Y$, which also has the Schur property. On $[0,1]$
choose independent uniform words $U_n$ of length $n$ by using
successive disjoint groups of $n$ binary digits. The values at the
dyadic endpoints do not matter. Put $w_n(t)=v_{U_n(t)}$.
These vectors are weakly null in $L_1([0,1],Y)$. In fact, for
distinct $n_1,\ldots,n_m\ge d$, the probability of a collision
among the prefixes of length $d$ is at most $\binom m2 2^{-d}$.
By \eqref{orthogonal},
\[
 \Big\|\frac1m\sum_{j=1}^m w_{n_j}\Big\|_{L_1([0,1],Y)}
 \le m^{-1/2}+\binom m2 2^{-d}.
\]
Choosing $m$ and then $d$ large shows that the convex hull of every
subsequence contains zero in its norm closure.

\smallskip
\noindent\textit{Averaging in the coordinate directions.}
For each word $s$ of length $n$ let $\theta_s$ on $\R$ be the sum
of the triangular tents of height one on the dyadic intervals specifying
$U_n=s$, extended by zero. The tents vanish at the endpoints. At each
$t$ at most one $\theta_s(t)$ of a given level is nonzero and
$\int_0^1\theta_{U_n(t)}(t)\dd t=1/2$. Choose $a_n>0$ with
$\sum_n 2^n a_n<\infty$ and
\[
  a_n\sum_{|s|=n}\Lip(\theta_s)\le 2^{-n}.
\]
Let $y=\sum_s y_s v_s$, where the $y_s$ are independent and uniform
on $[0,a_{|s|}]$. The series converges uniformly in the choices of the
coordinates. Write $y^{s,c}$ for $y$ with coordinate $s$ replaced by $c$.

For a simple function $w$ with values in a finite coordinate span set
\[
 Sw=\int_0^1\E_y\sum_s \frac{w_s(t)}{a_{|s|}}
   \big(\delta_{(t,y^{s,a_{|s|}})}-\delta_{(t,y^{s,0})}\big)\dd t
       \ \in\F(X).
\]
This defines a contraction from $L_1([0,1],Y)$ to $\F(X)$. To see
the bound, fix $t$ and the remaining coordinates. For $f\in\Lip_0(X)$
apply finite-dimensional Rademacher differentiation in the finitely
many coordinates occurring in $w$. Integration of each partial derivative
on its interval gives the displayed difference divided by the interval
length. Their linear combination under the integral is the derivative
in the direction $w(t)$, bounded by $\|f\|_{\Lip}\|w(t)\|_Y$ almost
everywhere. Fubini's theorem and density give the assertion.

Finally put $\tau_n(u)=\max(0,\min(u,a_n))$ and
\[
 f_n(t,y)=\sum_{|s|=n}\theta_s(t)\tau_n(y_s).
\]
The map $(t,y)\mapsto(f_n(t,y))_n$ is Lipschitz into $\ell_2$.
Indeed, variation in $t$ costs at most $2^{-n}|t-t'|$ in coordinate
$n$, and at fixed $t$ the variation in $y$ costs at most
$\max_{|s|=n}|y_s-y'_s|$. Use $\|y-y'\|_2\le\|y-y'\|_Y$ and the fact
that the map vanishes at zero. Thus $(f_n)$ is weakly null in
$\Lip_0(X)$, by the adjoint of the linearization. But $Sw_n$ is
weakly null and
\[
 \pair{Sw_n}{f_n}=\int_0^1\theta_{U_n(t)}(t)\dd t=1/2.
\]
This proves the claim.
\end{proof}

\section{A compact subset of \texorpdfstring{$L_1[0,1]$}{L1[0,1]}}

We prove Theorem~\ref{diffuse}. First we construct the embedding of
$\ell_2$ into a free space. We then construct its left inverse. We give
the details of the averaging argument so that no assertion about
universality is needed from \cite{H}.

\subsection{An averaging lemma}
Let $W$ be a Banach space, $E\subset W$ finite dimensional and $\mu$
a probability with smooth compactly supported density $\rho$ on $E$
with respect to Lebesgue measure. For $v\in E$ put
\[
 D(\mu,v)=-\int_E \delta_x\,\partial_v\rho(x)\dd x\in\F(W).
\]
This element belongs to $\F(\supp\mu\cup\{0\})$ and is linear in $v$.
A change of variables shows that
\[
 D(\mu,v)=\lim_{h\to0}\int_E\frac{\delta_{x+hv}-\delta_x}{h}\dd\mu(x),
 \qquad \|D(\mu,v)\|\le\|v\|.
\]
The limit is in norm, by convergence of the difference quotients of
the density on a common compact set. Write
$T_y\delta_x=\delta_{x+y}-\delta_y$. Then $T_y$ is a linear isometry
of $\F(W)$, strongly continuous in $y$, as follows first on evaluations
and then by density. Convolution in a complementary subspace gives
\begin{equation}\label{translations}
 D(\mu*\nu,v)=\int T_yD(\mu,v)\dd\nu(y)
\end{equation}
when $\nu$ has a smooth compactly supported density there.

\begin{lemma}\label{average}
Let $E,H\subset W$ be finite dimensional with $E\cap H=\{0\}$, let
$\mu$ be as above on $E$, and let $q\in S_{H^*}$, $p\in S_H$ with
$q(p)=1$. Fix a real random variable $Z_0$ with a smooth probability
density compactly supported in $(1/2,1)$. Given $\eta,\rho_0>0$, there
is a probability $\nu$ with smooth density on $\ker q$, supported in
$\rho_0 B_{\ker q}$, such that for every sufficiently small $a>0$ the
laws
\[
 \mu_b=\operatorname{law}(x+y+baZ_0p),\qquad b\in\{-1,1\},
\]
where $x\sim\mu$, $y\sim\nu$ and $Z_0$ are independent, satisfy
\begin{equation}\label{averaging}
 \Big\|\E_b D(\mu_b,v+bw)-D(\mu,v)
               -q(w)\E_b D(\mu_b,bp)\Big\|\le\eta
\end{equation}
for all $v\in B_E$ and $w\in B_H$. Here $\E_b$ is the arithmetic
mean over the two signs.
\end{lemma}
\begin{proof}
Choose $\nu$ concentrated sufficiently near zero so that
$\|D(\mu*\nu,v)-D(\mu,v)\|\le\eta/2$ uniformly on $B_E$.
This follows from \eqref{translations} and compactness of
$D(\mu,B_E)$. In dimension zero use the unit mass at zero.
Put $w'=w-q(w)p$. Then $w'\in\ker q$ and $\|w'\|\le2$.
Apply \eqref{translations} again, this time in the direction $p$.
For $a$ small enough,
\[
 \|D(\mu_b,v+bw')-D(\mu*\nu,v+bw')\|\le\eta/2
\]
uniformly for both signs and all the indicated vectors, again by
compactness. Averaging cancels the term in $w'$, proving
\eqref{averaging}. The measures $\mu_b$ have smooth densities since
$E\oplus H=E\oplus\ker q\oplus\R p$.
\end{proof}

\subsection{The choice of functionals}
Take $W=L_1(\Omega)$, where $\Omega$ carries the fair product measure
on countably many signs $z,r_1,r_2,\ldots$. This is $L_1[0,1]$ by
binary expansion. Let $E_j$ consist of the functions of
$z,r_1,\ldots,r_j$ and put $H_j=r_j E_{j-1}$ for $j\ge1$.
Thus $E_j=E_{j-1}\oplus H_j$. We use elements of $H_j$ also as bounded
functionals by integration. They annihilate $E_{j-1}$ and $H_i$ for
$i\ne j$.

Partition the successive positive integers into groups of lengths
$2,3,4,\ldots$. In group $n$ write $I_n$ for its first $n$ indices and
$j_n$ for its last index. We use a second sequence of signs $b_i$,
independent of the variables on $\Omega$. A history of length $j-1$ is
$s=(b_1,\ldots,b_{j-1})$. We specify for each such history
$q_j^s\in H_j$ of supremum norm one and $p_j^s\in H_j$ of $L_1$-norm
one, with $q_j^s(p_j^s)=1$.

For $j\in I_n$ put $q_j^s=p_j^s=zr_j$. For each $n$ fix a bijection
$\kappa_n\colon\{-1,1\}^{I_n}\to\{2^{-n},2\cdot2^{-n},\ldots,1\}$.
For $j=j_n$ define
\begin{equation}\label{branch}
 d_i^s=\kappa_i\big((b_k r_k)_{k\in I_i}\big)\quad(1\le i\le n),
 \qquad q_{j_n}^s=r_{j_n}d_n^s\,
       \one_{\{\sum_{i=1}^n(d_i^s)^2\le4\}} .
\end{equation}
The event $A=\{d_n^s=1,\ d_i^s=2^{-i}\ (i<n)\}$ has positive
probability. Take $p_{j_n}^s=r_{j_n}\one_A/\mathbb P(A)$.
This gives the required norm and pairing assertions. Along any
fixed history the $d_i^s$ already determined are unchanged by extension
of the history. Consequently, writing $b_{<j}$ for the prefix of
length $j-1$, we have
\begin{equation}\label{square}
 \sum_{n\ge1}|q_{j_n}^{b_{<j_n}}(\omega)|^2\le4
 \qquad\text{for all }b,\omega .
\end{equation}

The following identity explains the choice of the first $n$ signs
in each group. Given $t=(t_n)\in B_{\ell_2}$, round $|t_n|$ upwards
to the smallest available value $d_n^*$ of $\kappa_n$. Then
\[
 \|(d_n^*)\|_2\le1+\|(2^{-n})\|_2<2 .
\]
Let $(c_k)_{k\in I_n}=\kappa_n^{-1}(d_n^*)$. Put $\lambda_k=c_k$
on $I_n$ and $\lambda_{j_n}=t_n/d_n^*$. Starting with $V_0=1$, set
\[
 W_j(s)=\lambda_j r_j V_{j-1}(s),\qquad
 V_j(sb)=V_{j-1}(s)+b W_j(s).
\]
Here $sb$ denotes concatenation with one sign. By induction $V_j$
is nonnegative of integral one, independent of $z$, and
$W_j(s)\in B_{H_j}$. On the support of $V_{j_n-1}(s)$ the factors
$1+b_k c_k r_k$ force $b_k r_k=c_k$ for all earlier $k$ in the
sets $I_i$. Thus $d_i^s=d_i^*$ for $i\le n$ there. Using
\eqref{branch} and independence of $z$ gives
\begin{equation}\label{coding}
 q_j^s(W_j(s))=
 \begin{cases}
 0 & j\in I_n,\\
 t_n & j=j_n .
 \end{cases}
\end{equation}
The functionals $q_j^s$ and the vectors $p_j^s$ were chosen
independently of $t$.

\subsection{The compact set and the upper estimate}
Start with a smooth compactly supported probability $\mu_\varnothing$
on $E_0$. Given $\mu_s$ for all histories of length $j-1$, apply
Lemma~\ref{average} with $E=E_{j-1}$, $H=H_j$,
$q=q_j^s|_{H_j}$, $p=p_j^s$ and $\eta=\rho_0=2^{-j}$.
Choose a common $a_j>0$ small enough for all histories at this
level, with $a_j\le a_{j-1}/4$, where $a_0=1$. Denote the two new
measures by $\mu_{sb}$ and put $K_s=\supp\mu_s$. Thus points of
$K_{sb}$ have the form
\begin{equation}\label{children}
 x+y+ba_j u p_j^s,\qquad
 x\in K_s,\quad y\in H_j\cap\ker q_j^s,\quad
 \|y\|\le2^{-j},\quad 1/2<u<1 .
\end{equation}
The closure $K$ of the union of all $K_s$, with $0$ adjoined, is
compact. Indeed truncation at level $m$ leaves an error at most
$\sum_{j>m}(2^{-j}+a_j)$ and there are only finitely many compact
sets through level $m$.

For $j=j_n$ define
\[
 U_n=\E_{s,b} D(\mu_{sb},bp_j^s)\in\F(K)
\]
with uniform averaging over all signs through level $j$.
For fixed $t\in B_{\ell_2}$ as above let
$S_j=\E_{|s|=j}D(\mu_s,V_j(s))$. We have $\|S_j\|\le1$.
By \eqref{averaging} and \eqref{coding},
$\|S_j-S_{j-1}\|\le2^{-j}$ for $j\in I_n$ and
$\|S_{j_n}-S_{j_n-1}-t_nU_n\|\le2^{-j_n}$. Hence
\begin{equation}\label{J}
 \Big\|\sum_{n=1}^N t_n U_n\Big\|\le 3 .
\end{equation}
This defines a bounded linear operator $J\colon\ell_2\to\F(K)$,
$Je_n=U_n$. All estimates in $\F(W)$ hold in $\F(K)$ by scalar
extension.

\subsection{The map on the compact set}
For $x\in K_s$, $|s|=m$, set
\begin{equation}\label{coordinates}
 R_n(x)=
 \begin{cases}
  b_{j_n}q_{j_n}^{b_{<j_n}}(x)& j_n\le m,\\
  0& j_n>m .
 \end{cases}
\end{equation}
Set $R(0)=0$. To see that the definition is consistent, consider the
first level $i$ where two histories differ, including termination of
one of them. The common functional $q_i^{b_{<i}}$ reads $b_i a_i u$
by \eqref{children}, since it annihilates all other levels.
For a terminated history it reads zero. Thus points whose histories
first differ at $i$ are at distance at least $a_i/2$. We treat $0$
as a history of length zero.

At level $m$ group the points according to their first $m$ signs,
recording termination if the history is shorter. This is a finite
partition, and the closures of the distinct parts are separated by
at least $a_m/2$. They give a partition of $K$ into compact sets,
called the cells of level $m$. Level zero has one cell. Let $R^{(m)}$
retain the coordinates in \eqref{coordinates} for $j_n\le m$ and set
the others to zero. On each cell $C$ it is the restriction of a linear
map of the form
\begin{equation}\label{cellmap}
 x\longmapsto\int_\Omega x(\omega)h_C(\omega)\dd\mathbb P(\omega),
 \qquad \|h_C(\omega)\|_2\le2 ,
\end{equation}
by \eqref{square}, where $h_C$ is simple and has finite-dimensional
range. Missing coordinates on terminated histories are zero. This
extends $R^{(m)}$ continuously to $K$. Moreover
\[
 \|R^{(m)}-R^{(m-1)}\|_{\infty,K}\le a_m,\qquad
 \|R-R^{(m)}\|_{\infty,K}\le 2a_{m+1}.
\]
Thus $R$ extends continuously to $K$. It is Lipschitz there. Indeed
up to the last common level the difference is bounded by twice the
distance by \eqref{cellmap}. If the first different level is $i$, the
two remaining tails have total norm at most $4a_i$, and the distance
is at least $a_i/2$. If there is no such level take the limit of
\eqref{cellmap}.

For $j=j_n$ and $|s|=j-1$ the restriction of $R$ to $K_{sb}$ is given
by \eqref{coordinates}. On that support its $n$th coordinate is
$bq_j^s$, the earlier functionals annihilate $p_j^s$ and all later
coordinates vanish. For a linear functional $\ell$ on $E_j$ one has
$\pair{D(\mu_{sb},v)}{\ell}=\ell(v)$ by integration by parts.
As the derivative of the density is supported on $K_{sb}$, the
same computation applies coordinatewise to the restriction of $R$.
We obtain
\begin{equation}\label{left}
 \widehat R D(\mu_{sb},bp_j^s)=e_n,\qquad
 \widehat R J=\id_{\ell_2}.
\end{equation}

\subsection{Changing the ambient space}
We show that $R$ admits a Lipschitz extension after any bi-Lipschitz
embedding $\iota\colon K\to X$ into a Banach space. Translating and
rescaling, assume $\iota(0)=0$ and
$\|x-x'\|_1\le\|\iota x-\iota x'\|_X$ for $x,x'\in K$.

First, the restriction of $R^{(m)}\circ\iota^{-1}$ to $\iota C$ has
an extension $F_C\colon X\to\ell_2$ with Lipschitz constant at most
$L=\sqrt{2\pi}$, independently of $m$ and $C$. Here is a direct proof.
Identify the range in \eqref{cellmap} with the first $d$ coordinates,
and define a unit vector
\[
 u(\omega)=\big(h_C(\omega)/2,\sqrt{1-\|h_C(\omega)\|_2^2/4}\big)
       \in\R^{d+1}.
\]
For a standard Gaussian vector $G$ in $\R^{d+1}$, the function
\[
 \iota x\longmapsto
 \int_\Omega x(\omega)\operatorname{sign}\pair{G}{u(\omega)}
                      \dd\mathbb P(\omega),\qquad x\in C ,
\]
is $1$-Lipschitz. Extend it to a $1$-Lipschitz function $\phi_G$ on
$X$ by the scalar infimum formula. There are finitely many possible
sign patterns since $u$ is simple, so measurability causes no problem.
Take
\[
 F_C(y)=\sqrt{2\pi}\big(\E[G_i\phi_G(y)]\big)_{i=1}^d .
\]
The identity $\E[G\operatorname{sign}\pair{G}{u}]=\sqrt{2/\pi}\,u$
for unit $u$ follows by rotational invariance. It gives the extension
property. Bessel's inequality for the orthonormal functions $G_i$
gives the Lipschitz bound. For zero range take the zero extension.

Put $r(y)=\operatorname{dist}(y,\iota K)$ and $c=1/100$.
Whenever $r(y)\le 2ca_m$ and $m\ge1$, all nearest points of $\iota K$
belong to the same level $m$ cell image, by separation. Write $F_m(y)$
for the corresponding $F_C(y)$ and set $F_0=0$ everywhere. The cell
choice is locally constant on this region, since there are finitely
many separated compact cells. For $r(y)\le 2ca_m$ we have
\begin{equation}\label{neighbor}
 \|F_m(y)-F_{m-1}(y)\|_2\le 2Lr(y)+a_m
\end{equation}
by comparison at a nearest point.

Define $\widetilde R=R\circ\iota^{-1}$ on $\iota K$ and set it equal
to zero for $r\ge2ca_1$. For $m\ge1$ put
\[
 \widetilde R(y)=
 \begin{cases}
 F_m(y) & 2ca_{m+1}\le r(y)\le ca_m,\\
 (2-r(y)/(ca_m))F_m(y)+(r(y)/(ca_m)-1)F_{m-1}(y)
                         & ca_m\le r(y)\le 2ca_m .
 \end{cases}
\]
The formulas agree at the endpoints. Near a transition we can fix both
cells and clip $2-r/(ca_m)$ to $[0,1]$. Indeed, even for $r<3ca_m$
the nearest points determine a unique level $m$ cell, locally constant
by separation. In this neighborhood the difference of the two fixed
extensions is bounded by $2Lr+a_m$ as in \eqref{neighbor}.
The coefficient has Lipschitz constant $1/(ca_m)$. Thus the local
Lipschitz constant on $X\setminus\iota K$ is bounded by
$L+(6Lca_m+a_m)/(ca_m)=7L+1/c$, including the endpoints.

At any nearest point $\iota x$ we have
$\|\widetilde R(y)-R(x)\|_2\le (L+2/c)r(y)$, by the tail estimate
for $R^{(m)}$ on the constant intervals and for $R^{(m-1)}$ on the
transition intervals. The same bound holds on the outermost region.
Hence $\widetilde R$ is continuous at $\iota K$. On a line segment
disjoint from $\iota K$ the uniform local Lipschitz bound gives the
same global bound by subdivision. If the segment meets $\iota K$, use
this argument up to the first and after the last intersection, and the
Lipschitz bound on $\iota K$ between those two points. This proves
that $\widetilde R$ is Lipschitz on $X$.

Let $P$ be the linearization of $\widetilde R$ and let
$\iota_\#\colon\F(K)\to\F(X)$ send $\delta_x$ to $\delta_{\iota x}$.
By \eqref{left}, $P\iota_\# J=\id_{\ell_2}$. Thus $\F(X)$
contains a complemented copy of $\ell_2$, which fails the DPP by its
unit vector basis. This applies to $L_1[0,1]$ by inclusion.
For $c_0$, take finite $r/4$-nets $D_r$ of $K$ at the scales
$r=2^{-k}\operatorname{diam}K$, $k\ge0$. The coordinates
$(r-\|x-z\|)_+$, $z\in D_r$, give a $1$-Lipschitz map into $c_0$.
For $x\ne y$ choose $\|x-y\|/4<r\le\|x-y\|/2$ and $z$ within $r/4$
of $x$. This coordinate separates the images by at least $3r/4$.
This proves Theorem~\ref{diffuse}.\hfill$\square$

\begin{corollary}\label{Lone}
For any measure $\mu$, the space $\F(L_1(\mu))$ has the DPP if and
only if every measurable set of positive finite measure contains an atom.
\end{corollary}
\begin{proof}
If the condition holds, any finite-measure set is, modulo a null set,
a countable union of atoms. Indeed, take a maximal disjoint family
modulo null sets within it. It is countable and the remainder is null.
Applying this to $\{|f|>1/n\}$ for $f\in L_1(\mu)$ identifies $L_1(\mu)$
isometrically with $\ell_1(\Gamma)$ by the normalized indicators of
the finite positive atoms modulo null sets. Apply Theorem~\ref{positive}.

Otherwise restrict to a set of finite positive measure having no atoms,
and normalize its measure. Repeated bisection into sets of equal measure
realizes the fair product signs on this set. Pullback, followed by
extension by zero and a constant rescaling, embeds $L_1[0,1]$
isometrically into $L_1(\mu)$. Theorem~\ref{diffuse} applies.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}